\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Gen}{\mathcal A}

\title[One odd atom and hidden group forces]{One atom of a different mass\\ rules out hidden group forces in a classical liquid}
\author{Chris Ozols}
\date{December 31, 2026}

\begin{document}

\begin{abstract}
If a model with forces between pairs of atoms fits the scattering from a liquid perfectly, can the liquid still have forces that need a whole group of atoms? We show that one atom of a different mass decides this. Take $N\ge2$ classical atoms of mass $m$ in a periodic cubic box at one temperature, with Newtonian motion from canonical initial data. The energy may be any smooth periodic function of the positions that is invariant under relabeling and common translations. Groups of any size may interact, but the energy must stay smooth when atoms overlap, so infinitely repulsive cores are excluded. Suppose that a model with a smooth, even, periodic pair potential reproduces exactly the following data: the static scattering and the fourth time derivative at time zero of coherent minus self scattering, at all wave vectors of the box; the sixth time derivative at time zero of the mean-square displacement of an ordinary atom; and the same number for a single atom of another mass. Then the true energy is the pair energy up to a constant. The data also determine the mean squared error in the force gradients for every trial pair potential. These statements have been proved formally in Lean~4. For one mass the question stays open. The question and the proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

Neutrons and X-rays that are scattered by a liquid show how the positions of its atoms are correlated in space and time. One often looks for a pair potential that reproduces such data. Real atoms also exert forces that depend on three or more atoms at once. If a model with pair forces fits the data perfectly, can the true liquid still have such group forces?

Henderson's theorem~\cite{Hen74} says that two \emph{pair} potentials with the same static pair correlations at the same density and temperature agree up to a constant. See~\cite{FHJ19} for precise conditions in infinite volume. The theorem does not tell us whether the true forces are pairwise. We add two data on the motion of ordinary atoms, both at time zero: the fourth time derivative of coherent minus self scattering, and the sixth time derivative of the mean-square displacement. Once these and the static scattering are known exactly, one more number settles the question for smooth energies. It is the second of these derivatives for a single atom that feels the same forces but has another mass.

\subsection*{The model in a box}
Let $N\ge2$, let $L>0$ be the side of the box, and let $T>0$ be the temperature in units of energy. We write $x=(x_1,\dots,x_N)$ with $x_i\in\R^3$. An \emph{admissible energy} is a $C^\infty$ function $U\colon(\R^3)^N\to\R$ that has period $L$ in each of the $3N$ scalar coordinates and is invariant under permutations of the atoms and under common translations of all atoms. A \emph{pair function} is an even $C^\infty$ function $p\colon\R^3\to\R$ with period $L$ in each coordinate. Its energy
\[
U_p(x)=\sum_{i<j}p(x_i-x_j)
\]
is admissible. The periodic sums of smooth radial functions of finite range are a special case.

All atoms have mass $m>0$, except that atom $1$ may have another mass $\mu>0$. With $m_1=\mu$ and $m_i=m$ for $i\ge2$, the motion is given by Newton's equations
\begin{equation}\label{eq:newton}
m_i\ddot x_i=-\nabla_iU(x)
\end{equation}
in $(\R^3)^N$. We do not put the atoms back into the box, so displacements make sense. The initial positions have the Gibbs law $\pi$ with density $e^{-U/T}/Z$ on $Q=[0,L]^{3N}$. The initial velocities are independent of the positions. Their $3N$ scalar components are independent centered Gaussians, with variance $T/m_i$ for the components of $v_i$. The total momentum is not fixed. We write $\E$ for the expectation. The position law does not depend on the masses.

For $k\in\Z^3$ let $\kappa=2\pi k/L$. The coherent and self scattering functions are
\[
F(k,t)=\frac1N\,\E\sum_{i,j}\cos\bigl(\kappa\cdot(x_i(t)-x_j(0))\bigr),\qquad
F_s(k,t)=\frac1N\,\E\sum_i\cos\bigl(\kappa\cdot(x_i(t)-x_i(0))\bigr),
\]
where all masses are $m$. The corresponding sine parts are zero, by stationarity and time reversal, so these cosine sums are the whole signal. Let $\sigma_\mu(t)=\E|x_1(t)-x_1(0)|^2$ be the mean-square displacement of atom $1$ when its mass is $\mu$ and the other masses are $m$. The case $\mu=m$ gives an ordinary atom. The four \emph{data} of $U$ are
\begin{equation}\label{eq:data}
S(k)=F(k,0),\qquad J(k)=\partial_t^4(F-F_s)(k,0),\qquad \Theta_m=\sigma_m^{(6)}(0),\qquad \Theta_\mu=\sigma_\mu^{(6)}(0),
\end{equation}
where $S$ and $J$ are functions of $k\in\Z^3$ and $\Theta_m,\Theta_\mu$ are numbers. The temperature and the masses are known.

\begin{theorem}\label{thm:main}
Let $N\ge2$, $L,T,m,\mu>0$ and $\mu\ne m$. Let $U$ be an admissible energy and $p$ a pair function. The four data~\eqref{eq:data} of $U$ and of $U_p$ agree, for all $k\in\Z^3$, if and only if there is a constant $C$ with $U=U_p+C$ on $(\R^3)^N$.
\end{theorem}

The mass $\mu$ can be as close to $m$ as we like, and one temperature and one density are enough. For $N=2$ every admissible energy is a pair energy, so the theorem has content about group forces from $N=3$ on. The next theorem says that the data measure the error of every trial pair function, also if it does not fit. Let $H_{ij}$ be the $3\times3$ matrix with entries $\partial^2U/\partial x_i^a\partial x_j^b$, and let $|\cdot|$ be the Euclidean norm of vectors and matrices. For a function $c\colon\Z^3\to\R$ with finite support let $c^\vee(r)=\sum_kc(k)\cos(\kappa\cdot r)$. Put
\begin{equation}\label{eq:DO}
D=\frac{m^2\Theta_m-\mu^2\Theta_\mu}{2T(1/m-1/\mu)},\qquad O=\frac{m^3\Theta_m}{2T}-D .
\end{equation}

\begin{theorem}\label{thm:rec}
Let $N,L,T,m,\mu,U,p$ be as in Theorem~\ref{thm:main}. Then the mean squared error
\[
R_p=\int_Q\sum_{j\ne1}\bigl|H_{1j}(x)+\nabla^2p(x_1-x_j)\bigr|^2\,d\pi(x)
\]
is finite. There are functions $c_l,d_l\colon\Z^3\to\R$ with finite support such that $c_l^\vee\to p$ and $d_l^\vee\to|\nabla^2p|^2$ uniformly on $\R^3$, and for all such sequences
\[
R_p=\lim_{l\to\infty}\Bigl(O-\frac{2m^2}T\sum_kc_l(k)J(k)+\sum_kd_l(k)\,(S(k)-1)\Bigr).
\]
\end{theorem}

For $j\ne1$ the matrix $-H_{1j}$ is the derivative of the force on atom $1$ with respect to the position of atom $j$, and $\nabla^2p(x_1-x_j)$ is its value for the pair energy. The next three theorems say that the data exist and that there is something to exclude. The first two are standard facts about ordinary differential equations and Gaussian integrals.

\begin{theorem}\label{thm:motion}
Let $N\ge2$, $L>0$, let $U$ be admissible and let $m_1,\dots,m_N>0$ be arbitrary. For all initial positions and velocities~\eqref{eq:newton} has exactly one solution on $\R$. It is $C^\infty$ in time, and at each time it depends continuously on the initial positions and velocities.
\end{theorem}

\begin{theorem}\label{thm:data}
Let $N\ge2$, $L,T,m,\mu>0$, where $\mu=m$ is allowed, and let $U$ be admissible. Then $e^{-U/T}$ is integrable on $Q$, $Z>0$, and the position law and the joint law of positions and velocities are probability measures. For all $k$ and $t$ the sums in $F$ and $F_s$ and the square in $\sigma_\mu$ are integrable, and $F(k,\cdot)$, $F_s(k,\cdot)$ and $\sigma_\mu$ are $C^\infty$ on $\R$.
\end{theorem}

\begin{theorem}\label{thm:three}
For $N=3$ and every $L>0$ there is an admissible energy $U$ with $U(-x)=U(x)$ such that there are no function $p\colon\R^3\to\R$, of any kind, and no constant $C$ with $U(x)=\frac12\sum_{i\ne j}p(x_i-x_j)+C$ for all $x$.
\end{theorem}

All five theorems are proved in Lean~4 (see Section~\ref{sec:provenance}). Version~1 also stated results for the infinite liquid and for a hot liquid with one mass, which we omit here because they have not been formalized.

\subsection*{Why an odd atom helps}
Let us call the third time derivative of a position the jerk. The jerk of atom $1$ is $-\mu^{-1}\sum_jH_{1j}v_j$. Its mean square contains the term $j=1$, which is the response of the force to the motion of the atom itself, with the weight $1/\mu$. The other terms, the response to the motion of the neighbors, have the weight $1/m$. Ordinary atoms show only the sum. A second mass separates the two parts. The part with $j\ne1$ is the first term of the square in $R_p$, the fourth derivative of scattering gives the mixed term, and static scattering gives the last one.

\subsection*{What stays open}
We do not know whether group forces can hide if there is only one mass.

\subsection*{Limits of the result}
All theorems are about a fixed number of atoms in a fixed periodic box, and we prove nothing here about the infinite liquid. The atoms are classical. The energies are smooth even when atoms overlap, so hard cores, the Lennard-Jones potential and all other repulsions that become infinite are excluded. The data are exact, for all wave vectors, and are time derivatives at one instant. We give no error bars, and we do not discuss how well these derivatives can be measured.

\subsection*{Related work}
The formula for the fourth moment of coherent scattering for a general energy is due to de Gennes~\cite[(22)]{dG59}, who then specializes to pair forces. Rahman~\cite{Rah75} proposed to compute pair forces from the zeroth and fourth moments of neutron data. Schommers~\cite{Sch77} objected that this does not give unique pair potentials for liquids like argon, since three-body forces show in the fourth moment. This was seen in simulations of two-dimensional argon. Hoheisel~\cite{Hoh81} found weaker effects on the dynamics in three dimensions. The last two papers compare particular models.

The idea of the odd atom is close to work on molecules. Decius~\cite{Dec52} changed the masses of atoms while the forces stay the same, in order to separate the force constants for small vibrations of linear molecules. In liquids, sum rules that contain the mean squared third derivative of an atom's position are known for isotopic fluids with pair forces: Tankeshwar~\cite{Tan91} obtained the second and fourth frequency sum rules of the velocity correlation, including the case of one heavy particle, and this is the closest earlier work that we know for the measurement with the odd atom. Sharma, Tankeshwar and Sharma~\cite{STS99} derived the sixth-frequency sum rule for two components. Toxvaerd~\cite{Tox85} studied how the self diffusion of a single heavy isotope depends on its mass. Fredrikze~\cite{Fre83} derived moments of neutron scattering for isotopic mixtures. The purpose of these papers is diffusion or the evaluation of scattering data, and we found no test for group forces in what we could read of them.

Among results on uniqueness, Wang, Stillinger and Torquato~\cite[Section~VII]{WST20} allow energies with terms for up to $n$ atoms, but assume that the densities of all groups of up to $n$ atoms are known. That three-body forces make fitted pair potentials depend on the state is discussed in~\cite{Lou02,JHL07}. The integration by parts behind our force identities is well known. A related identity between pair correlations, force correlations and force gradients for general energies is in~\cite[(11) and~(12)]{SHHS23}.

\section{Motion and data in the box}\label{sec:box}

Write $g_i=\nabla_iU\in\R^3$ and $A:B=\sum_{a,b}A^{ab}B^{ab}$, so that $|A|^2=A:A$. Since $p$ is even,
\begin{equation}\label{eq:pairH}
H_{ij}(U_p)(x)=-\nabla^2p(x_i-x_j)\qquad(i\ne j).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:motion}]
A continuous periodic function is bounded, so all derivatives of $U$ are bounded. Hence the vector field $(x,v)\mapsto(v,(-g_i/m_i)_i)$ is smooth and globally Lipschitz continuous, with some constant $K$. So there is exactly one solution on $\R$ for all initial values, it is smooth in time, and by Gronwall's inequality two solutions satisfy $|z(t)-z'(t)|\le e^{K|t|}|z(0)-z'(0)|$.
\end{proof}

Since $g_i$ is bounded, there is a constant $C$ with
\begin{equation}\label{eq:vbound}
|v(t)|\le|v(0)|+C|t|,\qquad|x(t)-x(0)|\le|t|\,(|v(0)|+C|t|).
\end{equation}
In all proofs \emph{periodic} means periodic with period $L$ in each scalar position coordinate. We call a finite sum of products of a smooth periodic function of $x$ and a monomial in the components of $v$ a \emph{polynomial observable}. Sums, products and partial derivatives of such functions are of the same kind, and each of them is bounded by $C(1+|v|)^d$ for some $C$ and $d$. Fix the masses and put
\[
\Gen f=\sum_i\Bigl(v_i\cdot\nabla_{x_i}f-\frac1{m_i}g_i\cdot\nabla_{v_i}f\Bigr).
\]
Along a solution, $\frac{d}{dt}f(x(t),v(t))=(\Gen f)(x(t),v(t))$. If no time is written, we mean time~$0$.

\begin{lemma}\label{lem:ibp}
Let $f$ and $h$ be polynomial observables.
\begin{enumerate}
\item[(a)] $T\,\E[\partial_{x_i^a}f]=\E[g_i^af]$ and $\E[v_i^af]=\frac T{m_i}\E[\partial_{v_i^a}f]$ for all $i$ and $a$.
\item[(b)] $\E[(\Gen f)h]=-\E[f\,\Gen h]$.
\item[(c)] The function $t\mapsto\E[f(x(t),v(t))\,h]$ is $C^\infty$, and its $n$th derivative is $\E[(\Gen^nf)(x(t),v(t))\,h]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The integral of $\partial_{x_i^a}(e^{-U/T}f)$ over $Q$ is zero, because $e^{-U/T}f$ is periodic. This is the first identity. The second one follows in the same way from the Gaussian density of $v_i^a$.

(b) By (a) for $v_i^af$ and for $g_i^af$ we have $\E[v_i^a\partial_{x_i^a}f]=\frac1T\E[g_i^av_i^af]=\frac1{m_i}\E[g_i^a\partial_{v_i^a}f]$. Summing over $i$ and $a$ we get $\E[\Gen f]=0$. Apply this to $fh$.

(c) By~\eqref{eq:vbound}, for $|t|\le t_0$ the integrands are bounded by $C(1+|v(0)|)^d$ with $C$ and $d$ that depend on $n$ and $t_0$. This is integrable, so we may differentiate under the integral.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:data}]
The function $e^{-U/T}$ is continuous and positive on the compact set $Q$. This gives the first statements. The sums in $F$ and $F_s$ are bounded. We write
\begin{equation}\label{eq:coscos}
\cos(\kappa\cdot(x_i(t)-x_j(0)))=\cos(\kappa\cdot x_i(t))\cos(\kappa\cdot x_j(0))+\sin(\kappa\cdot x_i(t))\sin(\kappa\cdot x_j(0))
\end{equation}
and apply Lemma~\ref{lem:ibp}(c). The function $u(t)=x_1^a(t)-x_1^a(0)$ satisfies $u^{(n)}(t)=(\Gen^{n-1}v_1^a)(x(t),v(t))$ for $n\ge1$. For $|t|\le t_0$ all these functions and $u$ are bounded by $C(1+|v(0)|)^d$. So $u^2$ is integrable, and $\E u^2$ can be differentiated under the integral any number of times.
\end{proof}

\section{Proofs of the theorems in the box}\label{sec:proofs}

\subsection*{Step 1: the sixth derivatives}
Let $u$ be as above. Then $u(0)=0$ and $u^{(n)}(0)=\Gen^{n-1}v_1^a$, so Leibniz's rule and Lemma~\ref{lem:ibp}(b) give
\[
\partial_t^6\,\E u^2\big|_{t=0}=12\,\E[v_1^a\Gen^4v_1^a]+30\,\E[(\Gen v_1^a)(\Gen^3v_1^a)]+20\,\E[(\Gen^2v_1^a)^2]=(12-30+20)\,\E[(\Gen^2v_1^a)^2].
\]
Moreover $\Gen v_1=-g_1/\mu$ and $\Gen^2v_1=-\mu^{-1}\sum_jH_{1j}v_j$. Averaging over the independent velocities and summing over $a$, we get
\begin{equation}\label{eq:jerk}
\Theta_\mu=\frac{2T}{\mu^2}\Bigl(\frac D\mu+\frac Om\Bigr),\qquad D=\int|H_{11}|^2\,d\pi,\qquad O=\int\sum_{j\ne1}|H_{1j}|^2\,d\pi .
\end{equation}
For pair forces, sum rules of this kind are in~\cite{Tan91}. The numbers $D$ and $O$ do not depend on the masses. So~\eqref{eq:jerk} also holds for $\mu=m$, and the two equations for $\mu\ne m$ and for $m$ give~\eqref{eq:DO}.

\subsection*{Step 2: the fourth derivative}
Now all masses are $m$. Let $f,h$ be smooth periodic functions on $\R^3$ and $i\ne j$. By Lemma~\ref{lem:ibp},
\[
\partial_t^4\,\E[f(x_i(t))h(x_j)]\big|_{t=0}=-\E[(\Gen^3f(x_i))\,v_j\cdot\nabla h(x_j)]=-\frac Tm\sum_b\E\bigl[\partial_{v_j^b}(\Gen^3f(x_i))\,\partial_bh(x_j)\bigr].
\]
The function $\Gen^2f(x_i)=v_i\cdot\nabla^2f(x_i)v_i-\frac1mg_i\cdot\nabla f(x_i)$ does not contain $v_j$. So in $\Gen^3f(x_i)$ the velocity $v_j$ occurs only in the term $v_j\cdot\nabla_{x_j}(\Gen^2f(x_i))$, and $\partial_{v_j^b}\Gen^3f(x_i)=-\frac1m\sum_aH_{ij}^{ab}\partial_af(x_i)$. Hence
\begin{equation}\label{eq:fourth}
\partial_t^4\,\E[f(x_i(t))h(x_j)]\big|_{t=0}=\frac T{m^2}\int\nabla f(x_i)\cdot H_{ij}\nabla h(x_j)\,d\pi .
\end{equation}
We use this for $f=h=\cos(\kappa\,\cdot)$ and for $f=h=\sin(\kappa\,\cdot)$, add the results and sum over $i\ne j$. By~\eqref{eq:coscos},
\[
J(k)=\frac T{Nm^2}\int\sum_{i\ne j}\cos(\kappa\cdot(x_i-x_j))\,\kappa\cdot H_{ij}\kappa\,d\pi .
\]
This is the distinct part of the known formula~\cite[(22)]{dG59}. For a smooth periodic function $\psi$ on $\R^3$ put
\[
X(\psi)=\frac1N\int\sum_{i\ne j}H_{ij}:\nabla^2\psi(x_i-x_j)\,d\pi,\qquad Y(\psi)=\frac1N\int\sum_{i\ne j}\psi(x_i-x_j)\,d\pi .
\]
Since $\nabla^2\cos(\kappa\cdot r)=-\cos(\kappa\cdot r)\,\kappa\kappa^{\top}$, we have for every $c$ with finite support
\begin{equation}\label{eq:XY}
X(c^\vee)=-\frac{m^2}T\sum_kc(k)J(k),\qquad Y(c^\vee)=\sum_kc(k)\,(S(k)-1).
\end{equation}

\subsection*{Step 3: uniform limits}
Clearly $|Y(\psi)|\le(N-1)\sup|\psi|$. In $X(\psi)$ the second derivatives of $\psi(x_i-x_j)$ are derivatives with respect to $x_i$. We integrate by parts twice in $x_i$. The integrand is periodic, so there are no boundary terms, and with $\varrho=e^{-U/T}/Z$ we get
\[
X(\psi)=\frac1N\sum_{i\ne j}\sum_{a,b}\int_Q\partial_{x_i^a}\partial_{x_i^b}\bigl(\varrho H_{ij}^{ab}\bigr)\,\psi(x_i-x_j)\,dx,\qquad\text{so}\quad|X(\psi)|\le C_U\sup|\psi| .
\]
Thus $X$ and $Y$ are continuous for uniform convergence. The functions $p$ and $|\nabla^2p|^2$ are continuous, periodic and even. By the Stone--Weierstrass theorem they are uniform limits of trigonometric polynomials, and we may take the even parts of these, which have the form $c^\vee$.

\subsection*{Step 4: the square}
The law $\pi$ is invariant under permutations of the atoms. So for each of the functions $|H_{ij}|^2$, $H_{ij}:\nabla^2p(x_i-x_j)$ and $|\nabla^2p(x_i-x_j)|^2$, the mean of the sum over $j\ne i$ does not depend on $i$. Expanding the square in $R_p$ we find
\begin{equation}\label{eq:square}
R_p=O+2X(p)+Y(|\nabla^2p|^2).
\end{equation}
The integrand is continuous on $Q$, so $R_p$ is finite. With~\eqref{eq:XY} and Step~3 this proves Theorem~\ref{thm:rec}.

\subsection*{Step 5: the exact test}
Suppose that $U$ and $U_p$ have the same data. By Theorem~\ref{thm:rec}, with the same sequences $c_l,d_l$ for both energies, $R_p$ has the same value for both. For $U_p$ it is $0$ by~\eqref{eq:pairH}. So $R_p=0$ for $U$. The integrand is continuous and nonnegative and the density of $\pi$ is positive. Hence $H_{1j}(x)=-\nabla^2p(x_1-x_j)$ for $j\ne1$ and all $x\in Q$, and by periodicity for all $x$. By symmetry the same holds for all pairs $i\ne j$. Let $w=U-U_p$. Then $\nabla_i\nabla_jw=0$ for $i\ne j$, so $\nabla_iw$ depends only on $x_i$. Since $w$ is invariant under common translations, so is $\nabla_iw$, and it is constant. Since $w$ is periodic, this constant is $0$. So $w$ is constant.

Conversely, if $U=U_p+C$, then the equations of motion, the law $\pi$ and the law of the velocities are the same, and so are the data. This proves Theorem~\ref{thm:main}.\qed

\begin{proof}[Proof of Theorem~\ref{thm:three}]
Let $b(r)=1-\cos(2\pi r^1/L)$, where $r^1$ is the first coordinate of $r$, and $U(x)=b(x_1-x_2)\,b(x_2-x_3)\,b(x_3-x_1)$. Since $b$ is even, $U$ is admissible and $U(-x)=U(x)$. Suppose that $U=\frac12\sum_{i\ne j}p(x_i-x_j)+C$. Since $b(0)=0$, the energy is $0$ if two atoms coincide. The positions $(0,0,0)$ give $3p(0)+C=0$, and $(r,0,0)$ gives $p(r)+p(-r)+p(0)+C=0$. So $p(r)+p(-r)=2p(0)$ for all $r$, and $U$ is identically $3p(0)+C=0$. But if the first coordinates of the atoms are $0,\frac L4,\frac L2$, then $U=1\cdot1\cdot2=2$.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
All theorems, propositions and corollaries of this version are proved in Lean~4 (version 4.35.0) with Mathlib. The formal statements are in the namespace \texttt{OddAtom}. Their names are, in the order of the theorems, \texttt{one\_odd\_atom}, \texttt{reconstruct\_error}, \texttt{global\_motion}, \texttt{smooth\_data} and \texttt{three\_atom\_example}. They have the same hypotheses and conclusions as here, and the proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The differences are in the form only. The atoms are numbered from $0$ to $n+1$ with $N=n+2$, and the odd atom has the number $0$. The pair energy is half of the sum over ordered pairs. The motion is defined by a choice among the solutions of~\eqref{eq:newton}, and \texttt{global\_motion} shows that there is exactly one. The scattering functions are the cosine sums above. The formal proof of Theorem~\ref{thm:three} uses the square of our example.

The formal statements are about a fixed number of atoms in a fixed periodic box. In Lemma~\ref{lem:ibp}(c) the Lean proof uses bounded $h$ and identifies the derivatives with powers of $\Gen$ at time zero. In~\eqref{eq:fourth} it takes $f=h$. We have not formalized these two statements in their full generality. The discussion of earlier work and the observations about periodic sums, the vanishing sine parts of the scattering functions and the pair representation for $N=2$ are also outside the formalization.

The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}. This paper refers to commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/3d051e6429feae5527e5af64ec1eb649eadf7c0f}{\texttt{3d051e6429fe}}.

\subsection*{Use of AI}
The question, the theorems and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) was shown summaries of recent preprints and was asked where one of them meets an old question in another field. It asked the question of this paper. The preprint was~\cite{Gla26}, which gives complete one-electron responses on eight modes that no number-conserving two-body Hamiltonian on these modes, with a ground state of the type considered there, can have. It gave only the idea.
\item In separate sessions GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) worked on the question and then checked each other's results. GPT-6.3 Astra found that two masses separate the two parts of the mean squared third derivative, and the test by the squared error in the force gradients. Claude Opus 5.6 found that one odd atom in a liquid of a single mass is enough, for energies with groups of any size.
\item GPT-6.3 Astra wrote the formal statement and a detailed proof for it, and GPT-6.2 Sol (OpenAI) criticized the statement. In separate sessions GPT-6.3 Astra and Claude Opus 5.6 compared the statement with the claims. GPT-6.3 Astra wrote the Lean proof.
\item Both GPT-6.3 Astra and Claude Opus 5.6 searched for earlier work, on the question and again on the results.
\item Claude Opus 5.6 wrote the text of version~1, including the present form of the proofs, and GPT-6.3 Astra checked the drafts. GPT-6.3 Astra shortened the text to version~2, and separate sessions of GPT-6.3 Astra and Claude Opus 5.6 checked the result.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorems~\ref{thm:main} and~\ref{thm:rec} in searches through December 31, 2026, but those searches were not exhaustive. We know \cite{Dec52,Fre83,Hen74,Hoh81,Rah75,Sch77,STS99,Tox85} only from their abstracts or from other papers, and of~\cite{Tan91} we saw only an incomplete text. The papers on isotopic fluids among them, \cite{Fre83,STS99,Tan91,Tox85}, are the most likely places for an earlier form of the test with the odd atom. We would be glad to hear of any work that we missed.

\end{document}